\documentclass[12pt,letterpaper]{article}
\usepackage{amsmath,amssymb,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{enumitem,etoolbox}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={The arithmetical complexity of attraction in multipopulation replicator flows},pdfauthor={Ruixue Yuan and Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\cont}{cont}
\DeclareMathOperator{\Int}{int}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\COF}{\mathrm{COF}}
\newcommand{\sig}{\Sigma^0_3}
\newcommand{\ii}{\mathrm i}
\newcommand{\W}{\mathcal W}
\newcommand{\Str}{\mathcal S}
\title{The arithmetical complexity of attraction\\ in multipopulation replicator flows}
\author{Ruixue Yuan and Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\vspace{-1.35em}
\begin{abstract}
Given a sink of the preference graph of a finite game, consider the mixed profiles that assign probability one to the sink. We prove that deciding whether this set attracts a neighborhood uniformly under the replicator flow is~$\sig$-complete for rational payoffs. The same classification holds for isolation of the set of points chain reachable from a sink vertex, existence of a minimal attractor, and containment of a given sink in a minimal attractor.

All four lower bounds hold in a fixed family of two-action games in which only one rational payoff shift varies. Every pure comparison stays strict, the sink is unique, and its content remains Lyapunov stable. Each integer missing from a computably enumerable set gives a distinct counter capacity at which a fixed program can run forever. Transport around punctures implements exact stack operations in a polynomial flow. Every backward orbit confined near the content but outside it must yield an infinite computation.
\end{abstract}
\begingroup
\makeatletter
\patchcmd{\l@section}{1.0em}{0.42em}{}{}
\makeatother
\small\setlength{\baselineskip}{12.2pt}
\tableofcontents
\endgroup

\section{Introduction}

How much can change when a player receives the same small bonus for one action against every pure profile of the opponents? The bonus may leave every unilateral preference unchanged. We show that even then, deciding from its exact rational value whether the replicator flow has a minimal attractor can be complete at the third level of the arithmetical hierarchy.

The distinction between rankings and payoff magnitudes already arises in a four-by-four game. With a fixed strict preference graph, a heteroclinic threshold separates attraction from instability~\cite[Theorem~1.1]{YuanSunThreshold}. In bimatrix games, weighted payoff inequalities give quantitative certificates of attraction~\cite[Theorem~3.2]{YuanSunCertificates}. A structural approach identifies minimal attractors with isolated sink chain components and gives~$\sig$ upper bounds for attraction of a sink's content and for two sinks to share a minimal attractor~\cite[Theorem~2.3 and Corollaries~2.4 and~6.2]{YuanSunMergers}. Both bounds are sharp, as we prove here. In restricted classes one can decide attraction by testing for a local source, including two-row games and strict three-by-three games~\cite[Theorems~2.1 and~4.1]{YuanSunSmall}. When both double-difference matrices have rank at most one, four cells suffice to witness failure of attraction~\cite[Theorem~1.1]{YuanSunLowRank}.

Biggar and Shames~\cite[Theorem~5.2]{BS} proved that the content of a sink lies in one chain component. Biggar and Papadimitriou~\cite{BP} showed how local sources can obstruct a one-to-one correspondence between sinks and attractors. In our family there is just one sink and no local source. Even the set of points chain reachable from each sink vertex stays fixed. What changes is whether exterior invariant sets accumulate on it.

Andrade, Frongillo and Piliouras~\cite{AFP} simulate computation in replicator dynamics to study reachability from prescribed initial conditions. Hirota~\cite{Hirota} studies the probability of convergence to a specified strict pure equilibrium under random initialization. Uniform attraction requires control of every initial point in a neighborhood, including points on all its boundary faces. In our construction, proving attraction requires ruling out spurious infinite computations from arbitrary initial states.

\subsection{Attraction and chain reachability}

Let~$A_i$ be the finite action set of player~$i$, let~$A=\prod_i A_i$ and put~$X=\prod_i\Delta(A_i)$, where~$\Delta(A_i)$ is the probability simplex. Extend the payoffs~$u_i$ by independent mixing. The replicator flow~$\varphi_s$ solves
\begin{equation}\label{rd}
 \dot x_{i\alpha}=x_{i\alpha}g_{i\alpha}(x)\,,\qquad
 g_{i\alpha}(x)=u_i(\alpha,x_{-i})-u_i(x)\,.
\end{equation}
Every product face and its relative interior are invariant in both time directions. We use the relative topology of~$X$ and the sup norm.

The \emph{preference graph} on~$A$ has an arc for each unilateral switch that weakly increases the switching player's payoff. Ties give both arcs. A \emph{sink equilibrium}, or \emph{sink}, is a strongly connected component with no outgoing arc. Given a sink~$H$, put
\begin{equation*}
 K=\cont(H)=\Big\{x:\prod_i\supp x_i\subseteq H\Big\}\,,\qquad
 Z(x)=\sum_{\alpha\notin H}\prod_i x_{i,\alpha_i}\,.
\end{equation*}
The \emph{content}~$K$ is the union of the product faces whose vertices all belong to~$H$. Equivalently, $K=Z^{-1}(0)$.

\begin{definition}
A nonempty compact invariant set~$D$ is \emph{attracting} if it has a neighborhood~$U$ such that
\begin{equation}\label{uniform}
 \lim_{s\to\infty}\sup_{x\in U}\dist(\varphi_s x,D)=0\,.
\end{equation}
A \emph{minimal attractor} is an attracting set with no proper attracting subset. We allow~$D=X$.
\end{definition}

Uniform attraction implies Lyapunov stability. For large times use~\eqref{uniform}, and on the remaining compact time interval use continuity and invariance. Conversely, stability and pointwise attraction on a neighborhood give uniform attraction on a smaller compact neighborhood. Indeed, each point has a time at which a whole open set around it enters a prescribed stability neighborhood. Take a finite subcover and the largest of the corresponding entry times.

\begin{definition}
A \emph{local source} for~$H$ is a point of~$K$ that is a quasi-strict Nash equilibrium of the game with all payoffs negated on some subgame face~$Y\not\subseteq K$ containing the point. In the original game, each player's actions in use have equal payoff and every unused action available in~$Y$ pays strictly more.
\end{definition}

Write~$F=\varphi_1$. For a vertex~$h\in H$, let~$D(h)$ be the set of points~$x$ \emph{chain reachable} from~$h$. For every~$\varepsilon>0$ there must be a finite sequence~$h=x_0,\ldots,x_n=x$, $n\ge1$, with~$\|Fx_j-x_{j+1}\|_\infty<\varepsilon$ at every step. A compact invariant set~$D$ is \emph{isolated} if some compact neighborhood~$N$ satisfies
\begin{equation*}
 D=\{x:F^j x\in N\text{ for every }j\in\Z\}\,.
\end{equation*}
This agrees with isolation for the flow. Given a flow isolating neighborhood, shrink it so that every unit orbit segment starting in the smaller neighborhood stays in the original one. The converse follows by sampling at integer times.

\subsection{The classification}
We encode rational payoffs by signed numerators and positive denominators. A decision problem is in~$\sig$ if membership of an input~$d$ has the form
\begin{equation*}
 \exists m\ \forall j\ \exists k\quad R(d,m,j,k)
\end{equation*}
with quantifiers over~$\N=\{0,1,\ldots\}$ and a decidable predicate~$R$. Completeness means that every problem in the class has a computable many-one reduction to it. There is no running time bound.

\begin{theorem}\label{main}
For explicit rational payoff tables the following four problems are~$\sig$-complete.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=1pt]
 \item Given a sink~$H$, is~$\cont(H)$ a minimal attractor?
 \item Given a vertex~$h$ in a sink, is~$D(h)$ an isolated invariant set?
 \item Does the game have a minimal attractor?
 \item Given a sink~$H$, does some minimal attractor contain~$H$?
\end{enumerate}
There is a fixed finite rational game~$\mathcal G_0$ with two actions per player and a player~$i_*$ such that all four problems remain~$\sig$-complete in the following family. Change only
\begin{equation}\label{shift}
 u^{(t)}_{i_*}(1,\alpha_{-i_*})=u^{(0)}_{i_*}(1,\alpha_{-i_*})+t
 \qquad\text{for every pure }\alpha_{-i_*}\,.
\end{equation}
For each fixed rational~$0<\xi\le1$, the only input needed is a rational~$t\in(0,\xi)$. Throughout~$0<t<1$ all unilateral comparisons are strict and the preference graph is fixed. Its unique sink~$H$ has no local source, and~$D(h)=\cont(H)$ for every~$h\in H$.
\end{theorem}

By Lemma~\ref{pre:face}, attraction of~$\cont(H)$ already implies minimality. Corollary~\ref{two} treats the common-attractor problem for two distinct sinks.

\paragraph{How the reduction works.}
Section~\ref{upper} obtains the upper bounds by enumerating rational trapping neighborhoods. For hardness the payoff shift~$t$ encodes an enumeration program. A separate probability~$a$ controls a counter capacity of order~$1/a$. Section~\ref{im:sec} arranges that unbounded capacities admitting an infinite computation correspond to infinitely many omissions from the enumerated set. Section~\ref{hol:sec} realizes the instructions by a rational polynomial differential equation with inequalities that allow slack.

The game in Section~\ref{guard:section} imposes these inequalities through payoff differences. Section~\ref{recovery} proves that a backward orbit staying outside but near the content yields a computation, and that genuine computations at unbounded capacities yield invariant sets approaching the content. Section~\ref{closing} uses gaps between successive capacities to determine chain reachability even when attraction fails.

\section{Rational trapping neighborhoods}\label{upper}

An attracting set can be specified by the inclusion~$F(N)\subseteq\Int_X N$ for a compact neighborhood~$N$. We first show that a rational description of the neighborhood suffices. The cost of deciding which invariant set it traps will then account for the two inner quantifiers.

\begin{lemma}[Backward orbits]\label{pre:back}
A nonempty compact invariant set~$D$ is attracting if and only if some compact neighborhood~$B$ satisfies
\begin{equation}\label{back}
 \{x:\varphi_{-s}x\in B\text{ for all }s\ge0\}=D\,.
\end{equation}
If the backward limit set~$\alpha(x)$ meets an attracting set, then~$x$ belongs to that set.
\end{lemma}
\begin{proof}
Take~$B$ inside a neighborhood as in~\eqref{uniform}. Apply uniform attraction to~$\varphi_{-s}x$ and let~$s\to\infty$. A subsequence of such times suffices for the last assertion.

Conversely, suppose points tending to~$D$ have forward orbits leaving~$\Int_X B$. Their first exit times tend to infinity by invariance and continuity on bounded time intervals. A limit of exit points is on the boundary and has its entire backward orbit in~$B$, contradicting~\eqref{back}. Thus some neighborhood stays in~$B$ for all future time. If attraction there fails to be uniform, take a limit of endpoints at times tending to infinity that stay a fixed positive distance from~$D$. Its entire past lies in~$B$, again a contradiction.
\end{proof}

Call a nonempty compact set~$N$ \emph{trapping} if~$F(N)\subseteq\Int_X N$. Call it \emph{rational} if it is the intersection of~$X$ with a finite union of closed rational boxes. Put
\begin{equation*}
 A(N)=\bigcap_{j\ge0}F^j(N)\,.
\end{equation*}

\begin{lemma}\label{trap}
Every attracting set~$D$ has arbitrarily small rational trapping neighborhoods~$N$ with~$A(N)=D$. Conversely, $A(N)$ is attracting for every trapping~$N$. A nonempty finite intersection of attracting sets is attracting.
\end{lemma}
\begin{proof}
Inside an open neighborhood~$O$ of~$D$ on which attraction is uniform, choose a compact neighborhood~$N_0$ whose forward iterates stay in~$O$. Stability gives this choice. Choose~$m\ge1$ with~$F^m N_0\subseteq\Int_X N_0$. Starting with~$N_m=N_0$ and working backwards for~$j=m-1,\ldots,1$, take compact neighborhoods~$N_j$ of~$F^j N_0$ inside~$O\cap F^{-1}(\Int_X N_{j+1})$. Then~$N'=\bigcup_{j<m}N_j$ is trapping. Cover~$F(N')$ by the relative interiors of finitely many rational boxes in~$\Int_X N'$, intersecting each box with~$X$. Their union~$N$ satisfies
\begin{equation*}
 D\subseteq F(N')\subseteq\Int_X N\subseteq N\subseteq N'\,.
\end{equation*}
Hence~$N$ is trapping and uniform attraction gives~$A(N)=D$.

Conversely, the decreasing compact sets~$F^jN$ approach their nonempty intersection uniformly. This intersection is the largest~$F$-invariant subset of~$N$ and lies in its interior. For all sufficiently small~$|s|$, the set~$\varphi_s A(N)$ lies in~$N$ and is~$F$-invariant, so it lies in~$A(N)$. Using both signs of~$s$ gives equality and hence flow invariance. Uniform continuity over a unit time interval gives~\eqref{uniform}. For the last assertion intersect the trapping neighborhoods and use invertibility of~$F$ to commute their intersection with each iterate.
\end{proof}

\begin{lemma}[Vertices and faces]\label{pre:face}
Every attracting set contains the content of some sink. If it contains one vertex of~$H$, it contains~$K$. Consequently, whenever~$K$ attracts, it is a minimal attractor.
\end{lemma}
\begin{proof}
On the relative interior of any product face choose one reference action~$\beta_i$ per player. In the remaining coordinates~$z_{i\alpha}=\log(x_{i\alpha}/x_{i\beta_i})$ the equations read
\begin{equation*}
 \dot z_{i\alpha}=u_i(\alpha,x_{-i})-u_i(\beta_i,x_{-i})\,.
\end{equation*}
Each right hand side is independent of that player's coordinates. The divergence vanishes, so the flow preserves Lebesgue volume in these coordinates.

Let~$D$ attract. On each face~$Y$ meeting~$D$, the intersection~$D\cap Y$ attracts for the restricted flow. Indeed, points of~$Y$ approaching~$D$ must approach~$D\cap Y$ by compactness. Choose a face of least dimension meeting~$D$. If its dimension is positive, the intersection lies in its relative interior, which in log ratios is a Euclidean space of positive dimension. Lemma~\ref{trap} gives a trapping compact neighborhood there. A compact set with nonempty interior mapped into its interior leaves a nonempty open subset uncovered, since the interior cannot also be closed. This contradicts finite volume preservation. Thus~$D$ contains a vertex.

Along a strict improvement edge the backward limit of each interior point is the initial vertex. Lemma~\ref{pre:back} and closedness propagate membership to the other endpoint. Along a tie every point is fixed, so the intersection with~$D$ is both open and closed on the edge. Hence~$D$ contains a sink and contains all of each sink it meets.

Induct on the dimension of a face~$Y$ all of whose vertices belong to~$D$. Once its boundary belongs to~$D$, any omitted point can be excluded from a compact trapping neighborhood~$N$ of~$D\cap Y$ in~$Y$. Then~$Y\setminus\Int_Y N$ is a nonempty compact trapping neighborhood for~$F^{-1}$ in the relative interior of~$Y$. This contradicts the same volume argument in reverse time. Finally, an attracting subset of~$K$ must contain a vertex of~$H$, hence all of~$K$.
\end{proof}

\begin{lemma}\label{inter}
For each~$h\in H$,
\begin{equation}\label{intersection}
 D(h)=\bigcap_{\substack{N\text{ rational trapping}\\ h\in N}} A(N)\,.
\end{equation}
In particular~$K\subseteq D(h)$, and~$D(h)$ is isolated if and only if it attracts.
\end{lemma}
\begin{proof}
Since~$Fh=h$, each~$A(N)$ in the intersection contains~$h$. By Lemma~\ref{trap} it has arbitrarily small trapping neighborhoods. Sufficiently fine chains starting at~$h$ cannot leave any given one of them, by the positive separation in the trapping condition. Thus~$D(h)\subseteq A(N)$.

If~$x\notin D(h)$, choose~$\varepsilon>0$ for which no~$\varepsilon$-chain reaches~$x$. The set~$U$ reached from~$h$ by~$\varepsilon/2$-chains is open by varying the last jump. This also gives~$x\notin\overline U$. Appending a step from a nearby endpoint gives~$F(\overline U)\subseteq U$. Apply Lemma~\ref{trap} to~$A(\overline U)$ to obtain a rational trapping neighborhood containing~$h$ and excluding~$x$. This proves~\eqref{intersection}, and Lemma~\ref{pre:face} gives the inclusion.

If~$D(h)$ is isolated, compactness places a finite intersection on the right of~\eqref{intersection} inside its isolating neighborhood. This intersection is invariant, hence equals~$D(h)$, and attracts by Lemma~\ref{trap}. Conversely, a trapping neighborhood isolates its limiting set.
\end{proof}

\begin{proposition}\label{up}
All four problems of Theorem~\ref{main} belong to~$\sig$.
\end{proposition}
\begin{proof}
\emph{Effective inclusions.}
For the vector field~$f$ in~\eqref{rd} compute rational bounds~$V_0\ge\|f\|_\infty$ and~$L\ge\max(1,\|Df\|_\infty)$ on~$X$ from its coefficients, using the induced matrix norm. For an integer~$j\ge0$ use~$jm$ Euler steps of length~$1/m$. If~$m$ exceeds a bound for all~$|g_{i\alpha}|$, the steps preserve nonnegativity and the simplex sums. The resulting map is a rational polynomial. The one-step truncation error is at most~$LV_0/(2m^2)$, so the accumulated error is at most
\begin{equation*}
 \frac{LV_0}{2m^2}\sum_{r=0}^{jm-1}(1+L/m)^r
 \le \frac{V_0\,3^{\lceil Lj\rceil}}{2m}\,.
\end{equation*}
Intersect the closed error neighborhood of the polynomial image of~$N$ with~$X$. For rational~$N$ this is a compact rational semialgebraic enclosure of~$F^jN$ with arbitrarily small excess. Inclusion of the enclosure in a given relatively open rational semialgebraic set is decidable by real quantifier elimination~\cite[p.~39]{Coste}. If the true inclusion holds, a sufficiently fine enclosure certifies it. With~$j=1$ this enumerates the rational trapping sets.

Let~$O$ range over finite unions of open rational boxes relative to~$X$. We can semidecide~$A(N)\subseteq O$ by searching for~$j$ with~$F^jN\subseteq O$, using nested compactness. We can also semidecide~$D(h)\subseteq O$. By~\eqref{intersection} it suffices to find finitely many enumerated neighborhoods of~$h$ whose intersection traps a set contained in~$O$. Run the searches in parallel. For~$K$, inclusion in~$O$ is decidable directly.

\emph{Counting quantifiers.}
For compact sets~$B,C$ with these inclusion tests,
\begin{equation*}
 B\subseteq C\quad\Longleftrightarrow\quad
 \forall O\ \big(C\subseteq O\ \Longrightarrow\ B\subseteq O\big)\,.
\end{equation*}
Such open sets separate a compact set from each exterior point. The right side is~$\Pi^0_2$. For every~$O$ and every stage witnessing the premise, a stage witnessing the conclusion must exist.

For~(i) choose~$h\in H$ and ask for a rational trapping~$N$ containing~$h$ with~$A(N)\subseteq K$. The reverse inclusion holds by Lemma~\ref{pre:face}. For~(ii) replace~$K$ by~$D(h)$ and use Lemma~\ref{inter}. In each case the outer existential quantifier includes a stage certifying the trapping condition.

Choose a representative~$h_i$ of each sink. Every minimal attractor contains some~$h_i$ and equals~$D(h_i)$, since intersecting it with any attracting set containing~$h_i$ leaves it unchanged. An isolated~$D(h)$ is minimal exactly when
\begin{equation}\label{mutual}
 h_i\in D(h)\ \Longrightarrow\ h\in D(h_i)
 \qquad\text{for every }i\,.
\end{equation}
Necessity follows by intersection. Conversely, every attracting subset contains some~$h_i$, hence~$D(h_i)$ and therefore~$h$ and~$D(h)$. Nonmembership of a representative is semidecidable by searching for an open cover avoiding that point. Thus~\eqref{mutual} is a finite Boolean combination of~$\Pi^0_1$ conditions. Adding it to~(ii) gives the~$\sig$ test for~(iv), and a finite disjunction gives~(iii).
\end{proof}

\section{Cofiniteness and counter capacity}\label{im:sec}

Fix a standard effectively paddable enumeration~$(W_e)_{e\in\N}$ of the computably enumerable sets. We reduce from the cofinite index set
\begin{equation*}
 \COF=\{e:\N\setminus W_e\text{ is finite}\}\,.
\end{equation*}
We need one program whose finite counters all have the same capacity~$N$. For each index~$e$, a missing integer~$k$ will give exactly one capacity at which that program can run forever and repeatedly report~$e$. Uniqueness matters because a single missing integer must not produce unbounded capacities.

For completeness, recall the moving-marker proof of~$\sig$-completeness of~$\COF$ (see~\cite{Soare} for the hierarchy). Membership has the required form by asking for a cutoff beyond which every integer is eventually enumerated. Given~$\exists i\,\forall j\,\exists k\,R(d,i,j,k)$ with decidable~$R$, let the progress of~$i$ at stage~$s$ be the largest~$r\le s$ for which every~$j<r$ has a witness~$k\le s$. It increases without bound exactly for successful~$i$. At stage~$s$ introduce a marker for~$n=s$. Move every older marker~$n$ whenever the progress of some~$i\le n$ increases, enumerating the old position. Give all new positions distinct fresh numbers above~$s$, and enumerate every number at most~$s$ currently unmarked. The complement consists exactly of permanent marker positions. A successful~$i$ allows only markers~$n<i$ to stabilize. If none succeeds, every marker stabilizes. This enumeration is uniform in~$d$.

\subsection{Starting from an arbitrary configuration}

We use the effective form of Hooper's immortality theorem~\cite{Hooper}. For the tape model see also Kari and Ollinger~\cite{Kari}, and for the precise reduction see~\cite[Theorem~8.13]{Ganz}. Start with a machine on empty input that halts when~$k$ appears in~$W_e$. The theorem effectively gives a machine~$M_{e,k}$ on a two-way infinite tape such that
\begin{equation}\label{immortal}
 M_{e,k}\text{ runs forever from some state and tape}
 \quad\Longleftrightarrow\quad k\notin W_e\,.
\end{equation}
The starting state and the entire tape are free. This is essential because a trajectory in a small neighborhood need not begin at an initialization step.

We may take the alphabet to be binary. To encode a finite alphabet, use fixed-length blocks and halt on reading an illegal block. Each internal state of a block operation reaches a simulated step boundary or halts in bounded time. From the first such boundary the alignment is fixed. In an infinite run any unvisited blocks can be filled by valid symbols, since the simulator reads a whole block before overwriting it. Thus arbitrary internal starts introduce no extra infinite runs.

Split the tape into two infinite stacks. The head reads the top of the right stack and its left neighbor is on top of the left stack. To move right, push the new symbol onto the left stack and pop the right one. To move left, replace the current symbol on the right, then transfer the top of the left stack to the right. A stationary write just replaces the top symbol. Each operation takes a bounded number of elementary pushes and pops.

\begin{lemma}[A fixed interpreter]\label{im:program}
There is a finite control program with a fixed number of counters in~$\{0,\ldots,N\}$ and two infinite binary stacks, independent of the positive capacity~$N$, with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item A step reads the control state, zero and full flags and the two top bits. It changes the state, changes each counter by~$0$ or~$\pm1$, and makes at most one push or pop per stack. Illegal steps halt.
\item Every infinite run eventually consists of complete stages, each reporting the same index determined by~$N$. Let~$E_e$ be the capacities admitting an infinite run from some configuration that eventually reports~$e$ at every stage. There is a computable injection~$(e,k)\mapsto N(e,k)\ge256$ with
\begin{equation}\label{capacities}
 E_e=\{N(e,k):k\notin W_e\}\,.
\end{equation}
In particular, $E_e$ is finite exactly when~$e\in\COF$.
\item Each stage has an independent clock and a zero-to-full scan. Initialization clears every work counter. The sole state counter carried between stages is emptied when read, before the new state is written.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{One capacity per pair.}
Use the binary expansion of~$N$ as a certificate. Begin with a fixed nine-bit prefix starting in~$1$. Encode~$e,k$ and the complete computation of a fixed deterministic algorithm producing the transition table of~$M_{e,k}$. Use a canonical self-delimiting format, for instance encoding a word~$w$ by~$1^{|w|}0w$ and giving the number of frames. Fix frame widths from the input length and step number so that every cell possibly visited is included. Require the prescribed first frame, consecutive legal transitions, the first halting frame as last frame and no trailing bits. Use an explicit table with consecutively numbered states. The index and every state number fit in a counter. This gives exactly one valid~$N$ for each pair.

\emph{One simulated step per stage.}
Verify the certificate, copy its index into a cleared report counter and visit a distinguished report state. Read the saved machine state by decrementing it to zero while incrementing a cleared counter. Look up the transition for that state and the current symbol, perform the bounded sequence of stack operations for that transition, and write the new state. Failed checks, invalid state numbers and halting instructions stop the program. The two infinite stacks store only the tape.

A verifier can store the certificate, compare successive frames and scan the output table in at most~$c_1\log_2(N+1)$ binary work cells for an effective constant~$c_1$. Here is how to implement this bound with a fixed instruction set. Represent each of two finite work stacks by its binary word with a leading~$1$, stored in a fixed number of base-$(N+1)$ digits. Doubling and adding a bit, or halving with remainder, uses unit transfers to temporary digits with carries detected by the full flag. For example, to double a digit, remove units one by one and add two units per removal to a fresh digit, passing a carry on overflow. For division process digits from the high end, pairing units and carrying one unpaired unit as a full radix into the next division. A full radix is generated by one scan to full and one extra unit. These bounded loops also recover the binary expansion of~$N$ from a digit filled from zero. The two finite stacks implement a work tape. From correct initialization the number of work steps is bounded by~$(N+1)^d$ for a computable fixed~$d$. Cache the top bits and leave the infinite stacks untouched until the transition is selected. The deterministic scans terminate and cannot repeat a work configuration. There are at most~$C(N+1)^r$ such configurations for fixed effective~$C,r$. The tape update itself uses only boundedly many stack operations.

\emph{Removing arbitrary starts.}
Use~$q>d$ separate clock digits. From zero, overflow takes~$(N+1)^q$ ticks including waiting ticks. Carry and initialization steps are outside this count. After each work microstep increment the clock, always starting at the low digit. In a carry, decrease a full digit to zero and proceed to the next digit. The digit index only advances. Finished work waits, still ticking, until overflow. At overflow halt if the work is unfinished, and otherwise start initialization. Initialization clears clock, work and scan digits in order and runs the scan digit from zero to full and back. Carry and initialization loops move monotonically to one endpoint and do not call the work routine.

Even a start inside one of these loops must leave it or halt. Once ordinary clock increments begin, overflow occurs after finitely many increments unless the run halts earlier. Hence an infinite run reaches a full initialization. All subsequent stages verify the same certificate and simulate successive steps of its machine from some state and tape. Conversely an immortal configuration gives a run starting at initialization. Now~\eqref{immortal} gives~\eqref{capacities}.
\end{proof}

\subsection{Reading a counter with slack}

Let~$0<a\le1/100$ and write~$h_a=2\pi a$. Replace each counter by a real register~$u$ with changes~$0,\pm h_a$. At each step require
\begin{equation*}
 -0.4a\le u\le1+0.4a\,.
\end{equation*}
A zero flag requires~$|u|\le0.5a$ and a nonzero flag requires~$u\ge5.5a$. For full and nonfull use the same tests on~$1-u$. A step without valid flags is illegal.

\begin{lemma}\label{im:round}
An infinite real run has a tail interpreting an integer run with report~$e'$ and capacity~$N\in E_{e'}$ satisfying
\begin{equation*}\tag{R}\label{R}
 |1-2\pi aN|\le a\,.
\end{equation*}
Conversely, for~$N\in E_e$ and~$a=1/(2\pi N)$ there is an infinite run reporting~$e$ with every counter read exactly on the grid~$\{jh_a:0\le j\le N\}$.
\end{lemma}
\begin{proof}
Each monotone loop takes finitely many steps or halts, even from an arbitrary residue. Between carries a clock digit can increase only finitely often. Thus infinitely many ticks would force infinitely many carries into each successive digit and hence overflow. An infinite run must therefore complete a scan from zero to full. Its number~$N$ of increments satisfies~\eqref{R} by the two endpoint tolerances. Since~$h_a>6a$, this positive integer is unique.

Once a digit has read zero it has the form~$jh_a+\Delta$ after a net increase of~$j$ steps, with fixed~$|\Delta|\le0.5a$. For~$j<0$ or~$j>N$ it violates the global range. At~$j=0,N$ it is within~$1.5a$ of the corresponding endpoint, so only the appropriate endpoint flag can pass. For~$0<j<N$ its distance from either endpoint is at least~$(2\pi-1.5)a>0.5a$. A forbidden gap may stop a run, but cannot produce an incorrect flag.

Discard the first complete stage after a full initialization. Reading the saved state during that stage has brought the last uncleared digit to zero before rewriting it. Every subsequent step thus projects to an integer step at the same capacity~$N$. Lemma~\ref{im:program} identifies the report. For the converse use zero residues throughout and start with a correctly initialized run.
\end{proof}

\section{Exact stack operations in a polynomial flow}\label{hol:sec}

A pop expands errors. Even an accurate approximation to one step can therefore give a spurious infinite history. We approximate the paths driving the registers and arrange that the update depends only on the homotopy class of each path. This leaves the updates exact. The tolerances in Lemma~\ref{im:round} are needed only when reading the registers.

The capacity parameter~$a\in(0,1]$ and an index parameter~$b\in(0,1)$ are constant in this section. Compute a positive rational~$d_e$ and a rational~$b_e$ by
\begin{equation}\label{code}
 |d_e-2\pi e|<1/20\,,\qquad b_e=(1+d_e)^{-1}\,.
\end{equation}
This is possible also for~$e=0$. For a system~$dy/ds=P(y,a)$ in~$\R^k$ and tests~$L_j(y,a,b)$, let~$\Str_b$ and~$\W_b$ consist of those~$a$ admitting a solution for all~$s\in\R$ with the respective bounds
\begin{align*}
 \Str_b \quad&\text{(strong)} & y(s)&\in[1/4,3/4]^k\,, & L_j(y(s),a,b)&\ge0\,,\\
 \W_b \quad&\text{(weak)} & y(s)&\in[1/8,7/8]^k\,, & L_j(y(s),a,b)&\ge-ca^4
\end{align*}
for every~$s$ and every~$j$. The tests impose constraints on solutions of the same differential equation.

\begin{theorem}\label{hol:main}
One can effectively construct a fixed rational polynomial vector field~$P$, a finite list of rational polynomials~$L_j$ and a rational~$0<c\le10^{-3}$ such that for every~$b\in(0,1)$,
\begin{equation*}\tag{H}\label{H}
 \Str_b\subseteq\W_b\subseteq
 \left\{a\in(0,1]:\dist\left(\frac{1}{2\pi a},\Z\right)\le\frac1{2\pi}\right\}.
\end{equation*}
For every~$e$ we have
\begin{equation*}\tag{H0}\label{H0}
 \begin{aligned}
 \{1/(2\pi N):N\in E_e,\ N\text{ sufficiently large}\}&\subseteq\Str_{b_e}\,,\\
 \W_{b_e}\cap(0,b_e]&\subseteq\bigcup_{N\in E_e}\{a:|1-2\pi aN|\le a\}\,.
 \end{aligned}
\end{equation*}
\end{theorem}

The first inclusion in~\eqref{H0} realizes genuine computations. The second recovers a computation even after relaxing every test. The uniform gaps in~\eqref{H} apply also when~$b$ is not an index code. The values~$1/(2\pi N)$ will occur as initial probabilities, never as payoffs.

\subsection{Transport around punctures}

Each register has a driving path~$Z$ in a punctured complex plane. In this section~$Z$ denotes this path, distinct from the mass outside a sink. Complex equations stand for pairs of real equations. For a counter use base point~$1$ and
\begin{equation*}\tag{H1}\label{H1}
 dU=a\,\operatorname{Im}(dZ/Z)\,.
\end{equation*}
A turn around zero changes~$U$ by~$2\pi a$ times the winding number.

For a stack take~$Z\in\mathbb C\setminus\{0,1\}$ with base point~$1/2$, and transport a complex register~$Y$ by
\begin{equation*}\tag{H2}\label{H2}
 dY=\ii Y\,\frac{dZ}{Z}+\frac{dZ}{Z-1}\,.
\end{equation*}
Choose a continuous logarithm along the path. Then
\begin{equation*}
 d(Z^{-\ii}Y)=Z^{-\ii}\frac{dZ}{Z-1}\,.
\end{equation*}
The form on the right has a primitive on the universal cover. Thus transport in both~\eqref{H1} and~\eqref{H2} depends only on the homotopy class relative to the endpoints.

Consider the two based loops, for~$0\le\theta\le2\pi$,
\begin{equation*}
 \Gamma_0(\theta)=\tfrac12 e^{\ii\theta}\,,\qquad
 \Gamma_1(\theta)=1-\tfrac12 e^{\ii\theta}\,.
\end{equation*}
On~$\Gamma_0$ we have~$dY/d\theta=-Y+\ii Z/(Z-1)$. Its return is~$Y\mapsto\lambda Y+B_0$ with~$\lambda=e^{-2\pi}$. The forcing has modulus at most one, so~$|B_0|\le1-\lambda$. On~$\Gamma_1$ use the logarithm on the right half-plane. The residue at~$1$ gives the translation~$Y\mapsto Y+B_1$ with~$B_1=2\pi\ii(1/2)^{\ii}$. In the coordinate
\begin{equation*}
 A_0=\frac{B_0}{1-\lambda}\,,\qquad q=\frac{Y-A_0}{B_1}\,,
\end{equation*}
the loops act by~$q\mapsto\lambda q$ and~$q\mapsto q+1$. Traversing~$\Gamma_0$ and then~$\nu$ copies of~$\Gamma_1$, or reversing this path, implements
\begin{equation*}\tag{H3}\label{H3}
 \operatorname{push}_\nu(q)=\nu+\lambda q\,,\qquad
 \operatorname{pop}_\nu(q)=(q-\nu)/\lambda\,,\qquad \nu\in\{0,1\}\,.
\end{equation*}
A pop must pass the test for its announced top bit.

An infinite stack~$(b_0,b_1,\ldots)$ has code~$q=\sum_{j\ge0}b_j\lambda^j$ with~$|q-b_0|\le\lambda/(1-\lambda)<0.002$. Conversely, suppose each read of a bit~$\nu$ satisfies
\begin{equation*}\tag{H4}\label{H4}
 |q-\nu|<1/10
\end{equation*}
and every update obeys~\eqref{H3}. Even if the initial~$q$ is an arbitrary complex number, the history can be read from an infinite binary stack. Indeed, $|q|<1.1$ at a read. A push lands in the disk of the bit just pushed, disjoint from the other disk. A matching pop restores the original value exactly. Cancelling nested matched pairs proves that every return to an exposed stack position gives the same bit. Assign the initial bits as they are first exposed and fill unexposed positions arbitrarily.

\paragraph{Correcting the endpoints.}
The driving path need only come close to its base point at a reading time. Define the corrected register by transporting back along a short segment in a disk free of punctures. If~$T_n$ is this correction at the~$n$th reading and~$P_n$ is transport until the next reading, then
\begin{equation*}
 T_{n+1}P_n T_n^{-1}=M_n\,,
\end{equation*}
where~$M_n$ is the action of the loop obtained by adding the two short connectors. Adjacent corrections cancel. Keeping these loops in prescribed homotopy classes thus gives exact updates for all time. For a counter the correction is~$a$ times a small angle. For a stack it is an affine map tending uniformly to the identity on bounded registers. Only the comparison at a single read incurs an error.

\subsection{A polynomial driver for instruction sequences}

One letter records a legal instruction, including its incoming and outgoing states, all endpoint flags, both top bits and every operation. Consecutive letters must agree on the intervening state. We construct a periodic planar equation whose section can realize any one-sided sequence of letters. Tests at the section will impose the state and register conditions.

Use planar coordinates~$(\chi,\psi)$ and a clock~$\dot C=-S$, $\dot S=C$ on the unit circle. Read at~$(C,S)=(1,0)$. Choose disjoint rational closed intervals~$I_j\subset(-1/2,1/2)$, one per letter, with smaller rational intervals~$I_j^0\subset\Int I_j$ of positive length. By rational interpolation choose a polynomial~$g$ taking the values~$-4,4$ at the left and right endpoints of each~$I_j^0$. The ideal return map is
\begin{equation}\label{return}
 (\chi,\psi)\longmapsto (g(\chi)-\psi,\chi)\,.
\end{equation}
It is a quarter turn followed by a horizontal shear. On successive disjoint open arcs of the clock multiply~$(-\psi,\chi)$ and~$(g(\psi),0)$ by nonnegative smooth pulses of integrals~$\pi/2$ and~$1$, respectively. Leave a stationary arc on both sides of the section and a separate operation arc after the section and before the turn.

During the operation arc the ideal planar point is fixed. For each register and each letter traverse the required loop there, using a smooth nondecreasing reparametrization constant near the ends, or keep the path constant for an idle operation. Use disjoint cutoffs of~$\chi$ equal to one on neighborhoods of~$I_j$ to interpolate the displacements from the base point. This defines a smooth function~$Z(C,S,\chi,\psi)$ for each register, equal to its base point outside the operation arc. The interpolations between strips may hit punctures. We exclude these locations by explicit inequalities below.

Choose~$0<\delta<1/4$ rational so that the closed~$4\delta$-neighborhoods of the~$I_j$ are disjoint and lie in~$(-1,1)$. On a compact box containing all ideal period segments from~$\bigcup_j I_j\times[-1,1]$ with room to spare, approximate the planar velocities and all the driving functions in~$C^1$ by rational polynomials. Keep the circle clock exact. Smooth functions of the clock extend to the box by radial projection near the circle and a cutoff away from it. Continuous dependence over a single period and the chain rule give the following simultaneous bounds for sufficiently fine approximation.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item From every~$I_j\times[-1,1]$ the path stays in the box. The return errors relative to~\eqref{return} are less than~$1/4$ in~$\chi$ and~$\delta$ in~$\psi$.
\item On a fixed arc about the section, planar points are as close to their section values as required, and each~$Z$ is as close to its base point as required. During the full period, $Z$ is close in~$C^1$ in clock time to the loop for the initial letter. Uniform error less than~$1/8$ suffices for the connected loop to have the prescribed homotopy class by straight-line interpolation, since the ideal distance from the punctures is at least~$1/2$.
\end{enumerate}

A continuous path crossing~$I_j^0\times[-1,1]$ from left to right has return endpoints with first coordinates below~$-2$ and above~$2$. Its entire return has second coordinate in~$(-1,1)$. For any target strip take the first hit on its right side and the last preceding hit on its left side. The intervening subpath crosses the strip. Repeating the restriction on the initial path gives every finite word. Nested compactness of the sets of initial points realizing successive prefixes gives every one-sided infinite word.

Set~$J_i=I_i+[-2\delta,2\delta]$. The section test will allow~$(\chi,\psi)$ in a rectangle~$I_j\times J_i$ only when~$i$ may precede~$j$. For the small strips, from the second reading onwards the actual predecessor gives~$\psi\in I_i^0+[-\delta,\delta]$, with room to spare in~$J_i$. Conversely, the second-coordinate error and separation ensure that any permitted predecessor is the actual one.

\subsection{Polynomial tests at a section}

First bound the registers independently of the final accuracy of the section readings. For genuine codes the corrected counter lies in~$[0,1]$, and~$|A_0|\le1$ gives~$|Y|\le1+2\pi/(1-\lambda)<8$ at the base point. One unit counter loop or at most two half-radius stack loops have length at most~$2\pi$. With path and velocity errors below~$1/8$, the length over a period including the initial connector is less than~$8$, and the distance from the punctures exceeds~$1/4$. Integration of~\eqref{H1} and Gronwall's inequality in~\eqref{H2} give
\begin{equation*}
 |U|\le33\,,\qquad 1+|Y|\le9e^{32}\,.
\end{equation*}
Choose a rational box containing these bounds and the clock and planar paths in its interior. Map it by rational affine changes of coordinates onto~$[1/4,3/4]^k$. Use the inverse image of~$[1/8,7/8]^k$ as the larger box for the tests below. We can now refine the accuracy at the section on this fixed box. In the forward construction the corrected initial values at each step are genuine by exact transport, so the same bounds apply period by period.

We give polynomial tests in the original coordinates. Genuine readings will pass throughout a small arc about the section. Conversely, a tolerance of~$ca^4$ at the section must still enforce valid readings.

\paragraph{Transitions.}
For each allowed pair~$i,j$ take a continuous cutoff supported in the interior of~$I_j\times J_i$ and equal to one on a neighborhood of
\begin{equation*}
 I_j^0\times\big(I_i^0+[-\delta,\delta]\big)\,.
\end{equation*}
Approximate their sum minus~$1/2$ uniformly on the larger box by a rational polynomial to error less than~$1/8$. Require it to be nonnegative. Outside the allowed rectangles its value is less than~$-3/8$.

\paragraph{Stack bits.}
Approximate~$(Y-A_0)/B_1$ by a rational affine map~$Q$ of the two real coordinates to error less than~$1/200$. Approximate the bit of the current letter by a rational polynomial~$\nu(\chi)$ with the same accuracy on neighborhoods of the large strips. Require
\begin{equation*}
 (1/20)^2-|Q(Y)-\nu(\chi)|^2\ge0\,.
\end{equation*}
Arrange that the correction in normalized coordinates has size less than~$1/200$. Throughout the stationary arc the corrected value is the same as at the section, since the intervening path lies in the base disk. For a genuine stack the modulus in the test is less than~$0.002+3/200$. Conversely, tolerating~$10^{-3}$ in the inequality gives a corrected error at most~$\sqrt{(1/20)^2+10^{-3}}+3/200<1/10$, as required in~\eqref{H4}.

\paragraph{Counter flags.}
On the same arc arrange~$|U-u|<a/100$, where~$u$ is the corrected section value. For each of~$R=U$ and~$R=1-U$ require the three quantities
\begin{equation*}\tag{H5}\label{H5}
 R+\frac a4\,,\qquad
 \left(R-\frac a3\right)\left(R-\frac{59a}{10}\right)\,,\qquad
 \sigma(\chi)(R-3a)
\end{equation*}
to be nonnegative. Choose a rational polynomial~$\sigma$ below~$-1/2$ on strip neighborhoods announcing the corresponding endpoint and above~$1/2$ on those denying it. Only its sign and a lower bound on its modulus matter. An additive approximation to the threshold itself could swamp the scale~$a$.

On an exact grid the endpoint gives~$|R|<0.01a$ and a nonendpoint gives~$R>(2\pi-0.01)a$. Thus all three expressions have positive margins bounded below by a fixed multiple of~$a^2$. Conversely, even a tolerance of~$10^{-3}a^2$ gives~$R\ge-0.251a$. The middle product is at most~$-11a^2/30$ on~$[0.4a,5.8a]$, and on either remaining side a wrong sign in the last expression gives at most~$-1.3a$. After correction an endpoint is within~$0.41a$ and a nonendpoint is at least~$5.79a$ away. Applying the first bound at both ends gives the required global range.

\paragraph{The reported index.}
For the report register~$U_*$ choose a rational polynomial~$\sigma_*(\chi)$ between~$1/2$ and~$2$ on neighborhoods of reporting strips and negative on the other strip neighborhoods. Add
\begin{equation*}\tag{E}\label{E}
 b^2a^2-\sigma_*(\chi)\big[bU_*-(1-b)a\big]^2\ge0\,.
\end{equation*}
At~$b=b_e$ a genuine report of~$e$ gives~$|U_*-d_ea|<0.06a$. Other instructions pass automatically. Conversely, if~$a\le b_e$, division by~$b_e^2$ leaves a tolerance at most~$10^{-3}a^2$. Hence at a report~$|U_*-d_ea|\le\sqrt{2.002}\,a$. Once the run has reached the integer tail of Lemma~\ref{im:round}, the corrected report is~$2\pi ae'+\Delta$ with~$|\Delta|\le0.5a$. Thus
\begin{equation*}
 2\pi|e'-e|\le\sqrt{2.002}+0.5+0.01+0.05<2\,,
\end{equation*}
which forces~$e'=e$.

\paragraph{Continuous enforcement.}
Replace each section test~$J\ge0$ by
\begin{equation*}\tag{H6}\label{H6}
 J+M_1\big((C-1)^2+S^2\big)\ge0\,.
\end{equation*}
For genuine readings the chosen stationary arc and strip neighborhoods give all the required bounds on that arc. On the rest of the circle the multiplier of~$M_1$ has a positive lower bound. Choose one rational~$M_1$ large enough to cover the negative parts of the finitely many tests on the larger box for~$0\le a,b\le1$. At the section itself the added term vanishes.

\subsection{A rational vector field and complete solutions}

To fix the clock on every complete constrained orbit, use
\begin{equation*}
 \dot C=-S+C(1-C^2-S^2)\,,\qquad
 \dot S=C+S(1-C^2-S^2)\,.
\end{equation*}
Add the inequalities
\begin{equation*}
 \tfrac12\le C^2+S^2\le\tfrac32\,,\qquad
 a\le1/1000\,,\qquad |Z-\omega|^2\ge1/16
\end{equation*}
for each driver and each of its punctures~$\omega$. Each bound is a separate test. Differentiate the polynomial drivers along the clock and planar equations and substitute in~\eqref{H1} and~\eqref{H2}. Write complex fractions in real coordinates. Multiplying the entire rational vector field by the product of the squared real denominators gives a polynomial vector field. On the compact part of the larger box satisfying the relaxed distance tests, the multiplier is bounded above and away from zero, since~$1/16-10^{-3}>0$. Complete time in either parametrization therefore covers the whole real line. In the original clock time, $r=C^2+S^2$ satisfies~$\dot r=2r(1-r)$. Only~$r=1$ stays in the relaxed annulus for all positive and negative times. Also~$a\le0.002<1/100$ for a weak orbit.

All choices are effective. The pulses, cutoffs and loop parametrizations can be made~$C^2$ using polynomial ramps with zero first and second derivatives at their ends. Normalizing their integrals uses computable real numbers. The explicit partial rotations and shears give bounds on the ideal paths. On a larger compact box a Lipschitz bound and Gronwall's inequality control the one-period error. Bounds for the first two derivatives give effective uniform approximations of the functions and first derivatives by Bernstein polynomials, after which the coefficients can be rounded to rationals. Indeed a derivative of a Bernstein polynomial averages scaled first differences, which differ from the sampled derivative by a bound of order the mesh size. The binomial variance bounds the remaining averaging error. The constants in the affine correction are computable by integration along paths separated from the punctures. All accuracy requirements are strict. The coarse register bounds precede the choice of correction accuracy, and the planar driver is independent of the registers. After the affine scaling the vector field has the form~$P(y,a)$ and only the tests use~$b$.

\begin{proof}[Proof of Theorem~\ref{hol:main}]
Fix a common rational~$0<c\le10^{-3}$ within the above tolerances. For sufficiently large~$N\in E_e$, take~$a=1/(2\pi N)$ and~$b=b_e$. Start a genuine run at initialization and realize its infinite instruction word on the small strips. Initialize the registers by transporting their exact codes from the base points to the initial driver values. The corrected section values then agree with the run by induction. Starting at the second section, all continuous tests hold, including the predecessor test. This gives a forward orbit in the smaller box. Translate it by times tending to infinity and take a subsequential limit on compact time intervals. Bounded velocities and the closed inequalities give a complete strong orbit.

Conversely, a weak orbit crosses the section indefinitely. The rectangles give compatible consecutive letters. Corrected registers obey the exact updates~\eqref{H1} and~\eqref{H3}, with valid flags and top bits. The stack completion argument and Lemma~\ref{im:round} give~\eqref{R} for some~$N\in E_{e'}$. Dividing by~$2\pi a$ proves~\eqref{H}. At~$b=b_e$ and~$a\le b_e$, test~\eqref{E} identifies~$e'=e$, proving~\eqref{H0}. No identification for larger~$a$ is needed to decide accumulation at zero.
\end{proof}

\section{Binary games with a fixed strict preference graph}\label{guard:section}

We now turn the tests into payoff differences. The game will have~$m=2^q\ge4$ distinguished players, called competitors, who play action~$1$ with probabilities~$x_1,\ldots,x_m$. Write
\begin{equation*}
 V=\prod_{i=1}^m x_i\,.
\end{equation*}
Their joint entry event will have probability~$V$, and the sink content will be~$\{V=0\}$. As in the nonisolated example of~\cite[Section~4]{YuanSunMergers}, a small positive value of~$V$ will constrain all other coordinates along a backward orbit. Here the constraints must recover an entire computation. We also need strict comparisons at every pure profile.

From now on~$t$ is the payoff parameter. A prime denotes differentiation in \emph{backward} time~$\lambda$. Write
\begin{equation*}
 \ell(v)=\log\frac{v}{1-v}\,,\qquad
 \ell(v)'=G\quad\text{for}\quad v'=v(1-v)G\,.
\end{equation*}
The forward payoff difference of action~$1$ over action~$0$ is~$-G$. At endpoints we always use the probability equation. We first prescribe equations on the invariant subspace~$z=w=0$ of a matching pennies pair introduced below. We call this subspace the center. Players designated as \emph{neutral} have zero log odds derivative there and receive the common term~$Lz$ off it.

\subsection{Computation and tests}

Adjoin~$y_i-1/4$ and~$3/4-y_i$ to the list of tests~$L_j$ and denote the enlarged list by~$U_j$. Put~$c_0=\min(c,1/8)$. A neutral player with probability~$u$ supplies~$\mu=2u-1$. Let~$p=8$. Neutral probabilities~$a,b$ supply the parameters, and a separate neutral probability~$A_p$ will be tested for equality to~$a^p$. On synchronized copies the computation should satisfy
\begin{equation}\label{guard:clock}
 \ell(y_i)'=\mu\gamma A_p P_i(y,a)\prod_{d\ne i}y_d(1-y_d)\,.
\end{equation}
When~$A_p=a^p$, multiplication by~$y_i(1-y_i)$ gives the common time factor
\begin{equation}\label{timechange}
 \frac{ds}{d\lambda}=\mu\gamma a^p\prod_d y_d(1-y_d)\,.
\end{equation}
The small positive rational~$\gamma$ will give the tests time to detect any violation.

\paragraph{Independent copies.}
A player's difference can depend only on opponents, and must be affine in each of their probabilities. Give each~$y_i$ and each of~$a,b$ a group of binary players. Expand the polynomials in~\eqref{guard:clock} and in~$U_j$. Replace each power of degree~$d$ within a group by the average of the products over all~$d$-element subsets of that group, excluding the player whose difference is being defined. Use at least one more player than the highest required degree. In the tests no computation player needs to be excluded. Denote the resulting tests by~$\widetilde U_j$.

This substitution agrees with the polynomial on synchronized groups. When two members of a computation group have equal probabilities their derivatives coincide, by symmetry of the substitution. Uniqueness makes their equality hyperplane invariant and preserves the weak sign of their difference even if other equations distinguish the two players.

\paragraph{Triples.}
For each~$U_j$ add three players with probabilities~$r_{j,1},r_{j,2},r_{j,3}$. For~$\{i,d,f\}=\{1,2,3\}$ prescribe
\begin{equation}\label{guard:triple}
 \ell(r_{j,i})'=\mu\big[(r_{j,d}-1/2)(r_{j,f}-1/2)-\epsilon\widetilde U_j\big]\,.
\end{equation}
The square that appears upon synchronization will force a drift whenever a test stays negative. One further triple, indexed by~$*$, tests the size of~$V$. Put~$\kappa=1/(100m)$ and use a neutral probability~$A_m$ for~$a^m$. Set
\begin{equation}\label{guard:threshold}
 \begin{aligned}
 \ell(r_{*,i})'&=\mu\big[(r_{*,d}-1/2)(r_{*,f}-1/2)+\epsilon(\tau-V)\big]\,,\\
 \tau&=\frac14\left(\frac{\kappa}{m-1}\right)^m A_m\,.
 \end{aligned}
\end{equation}
As with computation players, differences of probabilities in each triple preserve their weak signs.

\paragraph{Checking equalities.}
In each computation group, each parameter group and each triple, fix a representative~$v_0$. For every other member~$\widehat v_0$ introduce a separate player with probability~$e_0$ and equation
\begin{equation*}
 \ell(e_0)'=\mu(v_0-\widehat v_0)\,.
\end{equation*}
Compute~$a^p$ and~$a^m$ by repeated squaring. Represent each output by a fresh neutral probability~$w_0$ and test~$w_0=v_1v_2$ by a new player with~$\ell(e_0)'=\mu(w_0-v_1v_2)$. For squaring, first make a distinct neutral copy of the factor and test their equality. Use the same linear tests for any separate copies of outputs, including~$A_m,A_p$ if the exponents coincide. Thus factors always belong to different players, and every circuit discrepancy is constant on the center. The equality tests themselves require no copies.

Finally the designated player~$i_*$ uses probability~$r_0$ with
\begin{equation}\label{reader}
 \ell(r_0)'=b-t\,.
\end{equation}
Here~$b$ is the representative of its group. All other equations use only players' actual probabilities. Let~$\mathcal R$ consist of the triple members and all equality testers, including~$r_0$.

\subsection{Matching pennies and competition}

For the independent matching pennies pair let~$z,w\in[-1,1]$ be centered probabilities, meaning twice the probability of action~$1$ minus one. Add two more players with centered probability~$\zeta$ and ordinary probability~$v$, respectively. On the entire space prescribe
\begin{equation}\label{coins}
 \begin{aligned}
 z'&=(1-z^2)w\,, & w'&=-(1-w^2)z\,,\\
 \zeta'&=(1-\zeta^2)w\,, & \ell(v)'&=z\zeta\,.
 \end{aligned}
\end{equation}
For example, the first equation gives backward log odds derivative~$2w$ for the underlying probability. The first integral~$(1-z^2)(1-w^2)$ has regular closed level curves in the interior away from the center. Each such curve is a periodic orbit. On the boundary~$z$ tends to~$1$ or~$-1$. The last two players will distinguish a nonconstant periodic orbit from the center.

Make a list with two copies of each of the following functions, using both signs separately,
\begin{equation}\label{monitors}
 2\mu-1\,,\quad 1\pm2z\,,\quad 1\pm2\zeta\,,\quad
 1\pm4(v-1/2)\,,\quad 1\pm4(r-1/2)\quad(r\in\mathcal R)\,.
\end{equation}
Choose~$m=2^q\ge4$ large enough to accommodate this list. Only the circuit for~$a^m$ depends on~$q$ in the count, and it adds only~$O(q)$ testers. Pad with ones and call the entries~$G_i$, $1\le i\le m$. Let~$\sigma_i=-1$ for the two copies of~$1-2z$ and~$\sigma_i=1$ otherwise.

Introduce neutral binary players whose pure profiles map onto~$\{0,\ldots,m\}$ by a fixed surjection. Write~$\omega_i$ for the probability of label~$i$ under their independent mixing. These multi-affine functions are nonnegative and sum to one. With~$a$ the original parameter player, put
\begin{equation}\label{competition}
 \begin{aligned}
 D&=m-3/2\,,\qquad \delta_0=\kappa/2\,,\\
 B_i&=\kappa aG_i+\sigma_i z(aD\omega_i+\delta_0)\,,\\
 X_i&=\ell(x_i)\,,\qquad X_i'=-B_i+\sum_{d\ne i}x_d\,.
 \end{aligned}
\end{equation}
No~$G_i$ uses~$a$ or any competitor. We have~$|\kappa G_i|\le3/(100m)<1/(8m)$. Duplicating each test in~\eqref{monitors} lets two competitors drive each other towards entry if the common test stays nonpositive.

Choose a rational bound~$M\ge1$ for all~$|\widetilde U_j|$ and~$|\tau-V|$ on the whole space. On the synchronized center with~$A_p=a^p$, choose rational~$L_0\ge1$ such that~$|U_j'|\le L_0\gamma a^p$ by~\eqref{guard:clock}. Coefficient bounds suffice. Fix
\begin{equation}\label{rates}
 \eta=\frac1{10^5m^2}\,,\qquad
 0<\epsilon\le\frac{\eta^2}{4M}\,,\qquad
 0<\gamma\le\frac{\epsilon c_0^2}{128L_0}
\end{equation}
with both free constants rational.

\subsection{Strict comparisons and the unique sink}

Complete the equations off the center by adding~$Lz$ to every backward log odds derivative except those of the competitors and the four players in~\eqref{coins}. Choose a rational~$L>1$ larger than the absolute values of all the expressions being modified at pure profiles, uniformly for~$0\le t\le1$. Checking both parameter endpoints suffices. In particular, all neutral players, including the selectors, now have backward log odds derivative~$Lz$, and~\eqref{reader} becomes
\begin{equation*}
 \ell(r_0)'=b-t+Lz\,.
\end{equation*}
Every resulting log odds derivative is multi-affine in opponents' probabilities alone. At each pure opponents' profile set the payoff of action~$0$ to zero and that of action~$1$ to the negative of this derivative. Independent mixing recovers the equations. This gives a rational base game and exactly the shift~\eqref{shift}.

\begin{lemma}\label{pure}
Every pure unilateral comparison is strict and independent in sign of~$t$. The unique sink~$H$ consists of the pure profiles with~$V=0$, and~$K=\cont(H)=\{V=0\}$.
\end{lemma}
\begin{proof}
The four players in~\eqref{coins} have strict comparisons at pure profiles. For players receiving the additional term, the sign is determined by~$z$. A competitor's forward gain from entry is~$B_i-j$, where~$j$ counts the other entrants. If~$a=0$, then~$B_i=\pm\delta_0$. If~$a=1$ and~$\omega_i=1$, the term~$\pm(D+\delta_0)$ has distance~$1/2-\delta_0$ from the nearest integer, larger than~$|\kappa G_i|$. For~$a=1$ and~$\omega_i=0$ the integer~$G_i$ is odd with~$|G_i|\le3$, so~$\kappa G_i\pm\delta_0$ is nonzero and strictly between~$-1$ and~$1$.

Fix the competitors' pure actions. The matching pennies pair follows a directed four-cycle independently of the rest. By moving around this cycle we can choose~$z$ to set each player receiving the extra term to either action. We can then set~$\zeta$ by choosing~$w$, set~$v$ by choosing~$z$ with~$\zeta$ fixed, and finish at the desired matching pennies profile. Only the player moving at each step needs to gain. Thus this layer is strongly connected.

For~$j\le m-2$, choosing~$a=\omega_i=1$ and~$z=\sigma_i$ allows entry, while~$z=-\sigma_i$ allows exit. For~$j=m-1$ entry is always unfavorable since
\begin{equation}\label{ceiling}
 B_i\le D+1/(4m)<m-1\,.
\end{equation}
All layers except full entry communicate by successive exits and entries, and the full layer has exits but no incoming edge. Finally~$V$ is exactly the mass assigned to that layer.
\end{proof}

\section{Backward orbits near the sink}\label{recovery}

The two directions of the reduction require different statements. From an arbitrary exterior backward orbit confined near~$K$ we must recover a weak solution. To obstruct attraction it suffices to realize one exterior invariant set for each strong solution. We deal first with the arbitrary orbit, including points on proper faces.

Choose a rational~$\rho$ satisfying
\begin{equation}\label{rho}
 \frac{D+1/(4m)}{m-1}<\rho<1\,.
\end{equation}
If~$\rho\le V<1$, then every~$x_i\ge V$. By~\eqref{competition} and~\eqref{ceiling} every interior competitor probability increases in backward time, and at least one is interior. Hence~$V'>0$ there. In what follows, a \emph{confined} backward orbit satisfies~$0<V\le\rho$ for all~$\lambda\ge0$.

\subsection{Excluding motion away from the center}

\begin{lemma}\label{strict:center}
Every confined backward orbit has~$z=w=0$, and~$a$ is a positive constant. No duplicated entry in~\eqref{monitors} is eventually nonpositive.
\end{lemma}
\begin{proof}
\emph{Boundary of the matching pennies square.}
Here~$z\to1$ or~$z\to-1$. In the first case take the pair with~$G_i=1-2z$ and in the second take~$G_i=1+2z$. By the choice of~$\sigma_i$, eventually~$B_i\le-\delta_0/2$ for both competitors, even without a positive lower bound on~$a$. Thus at least one competitor tends to one. Every selector bit has a limit because its interior log odds derivative is~$Lz$ and endpoints are fixed. Consequently every~$\omega_i$ has a limit.

If~$j$ competitors tend to one, $1\le j<m$, choose among the others an~$i$ with~$\lim\omega_i\le1/(m-j)$. Then
\begin{equation}\label{cascade}
 \limsup_{\lambda\to\infty}B_i\le\frac1{4m}+\frac{D}{m-j}<j\,,
\end{equation}
since~$j(m-j)\ge m-1$ and~$D=m-3/2$. The other competitors contribute at least~$j$ in the limit inferior, so~$x_i$ tends to one as well. Induction contradicts~$V\le\rho$.

\emph{Interior of the square.}
Let~$W=\operatorname{arctanh}w$. It is bounded by the first integral and~$W'=-z$. Each interior neutral probability~$v_0$ satisfies~$\ell(v_0)=\mathrm{const}-LW$, and neutral endpoints are fixed. Hence~$a$ and the~$\omega_i$ are continuous functions of~$W$ along the orbit. It follows that
\begin{equation}\label{primitive}
 \int_0^T z(aD\omega_i+\delta_0)\,d\lambda=O(1)\,,
\end{equation}
since the integrand is~$W'$ times a continuous function of~$W$. In particular~$\int_0^T B_i\,d\lambda\le T/(8m)+O(1)$. If one competitor is identically one or tends to one, integrating~\eqref{competition} forces every other finite log odds to tend to~$+\infty$. This again contradicts confinement. Thus all competitors are interior.

If a duplicated entry~$G_i$ is eventually nonpositive, the integrals of both corresponding~$B_i$ are bounded above by~\eqref{primitive}. The two log odds are bounded below, so both probabilities have positive lower bounds. Each then forces the other's log odds to infinity. The same argument for any two competitors excludes~$a\equiv0$.

\emph{Nonconstant cycles.}
The tests on~$\zeta,v$ now exclude fixed endpoints and convergence to endpoints. On a nonconstant interior cycle, $z$ has mean zero since~$W'=-z$, and
\begin{equation*}
 \zeta=f(z)=\tanh(\operatorname{arctanh}z+c_2)
\end{equation*}
for a constant~$c_2$, because both inverse hyperbolic tangents have derivative~$w$. The function~$f$ is strictly increasing. Denoting the period average by angle brackets gives
\begin{equation*}
 \langle z\zeta\rangle=\langle z(f(z)-f(0))\rangle>0\,.
\end{equation*}
Then~$\ell(v)'=z\zeta$ forces~$v\to1$, a contradiction. Only the center remains, where the neutral probabilities are constant and~$a>0$.
\end{proof}

\subsection{Extracting a complete weak solution}

\begin{proposition}\label{extract}
On a confined backward orbit, $b=t$ and~$a\in\W_t$. There is a fixed constant~$C_0>0$ such that~$V\le C_0a$ throughout. For each~$s_0>0$ there exists~$\delta(s_0)\in(0,\rho)$ such that no confined orbit with~$a\ge s_0$ satisfies~$V\le\delta(s_0)$ throughout.
\end{proposition}
\begin{proof}
By Lemma~\ref{strict:center} the neutral players are fixed and all competitors are interior. Take~$C_0>1/(8m(m-1))$. If~$V>C_0a$, every~$X_i'$ is at least~$(m-1)V-a/(8m)>0$. As~$V$ increases this lower bound persists, forcing~$V\to1$. Hence~$V\le C_0a$.

The test~$2\mu-1$ gives~$\mu>1/2$, and the tests on~$\mathcal R$ exclude fixed endpoints and convergence to either endpoint for each tester. Equation~\eqref{reader} therefore gives~$b=t$. For every other equality tester the discrepancy has a fixed weak sign by invariance of equality hyperplanes or constancy of neutral probabilities. Its log odds are monotone with finite limit. Since~$\mu>1/2$, the absolute discrepancy is integrable on~$[0,\infty)$. It is uniformly continuous by compactness and bounded velocity, so it tends to zero. In particular the constant circuit identities hold exactly, giving~$A_p=a^p$ and~$A_m=a^m$.

Let~$\mathcal L_-$ be the backward limit set. It is nonempty, compact and invariant, and every group is synchronized there. We claim that every triple lies in~$[1/4,3/4]^3$ on~$\mathcal L_-$. If all three probabilities on the original orbit ever exceed~$3/4$, all three log odds derivatives stay bounded below by a positive constant by~\eqref{rates}, forcing convergence to one. On the other hand, eventually the spread within each triple is below~$1/32$. If a coordinate is then at most~$1/4$, the other two are at most~$9/32$, so its log odds derivative is at least
\begin{equation*}
 \tfrac12\big((7/32)^2-\epsilon M\big)>0\,.
\end{equation*}
Each coordinate thus reaches~$1/4$ from below in finite time and cannot cross downwards. Synchronization in the limit gives the claim.

Along any complete orbit in~$\mathcal L_-$ the common coordinate~$r_j$ of an ordinary triple satisfies
\begin{equation*}
 \ell(r_j)'=\mu\big[(r_j-1/2)^2-\epsilon U_j(y,a,b)\big]\,.
\end{equation*}
If~$U_j<-c_0a^4$ at some time, it stays below~$-c_0a^4/2$ for at least the next~$16/(\epsilon c_0a^4)$ units of backward time. Indeed, $p=8$ and~\eqref{rates} give
\begin{equation*}
 L_0\gamma a^p\,\frac{16}{\epsilon c_0a^4}\le\frac{c_0}{8}a^4\,.
\end{equation*}
The log odds then rise by at least~$4$, exceeding the available width~$2\log3$. Hence every~$U_j\ge-c_0a^4$. The added box tests give~$1/8\le y_i\le7/8$. For this fixed~$a>0$, the time factor in~\eqref{timechange} is bounded away from zero throughout the complete orbit. Reparametrization gives a weak solution for all real time.

Finally, if~$a\ge s_0$, choose
\begin{equation*}
 0<\delta(s_0)<\min\left\{\rho,\frac18\left(\frac{\kappa s_0}{m-1}\right)^m\right\}.
\end{equation*}
If~$V\le\delta(s_0)$ throughout, then~$V<\tau/2$ on~$\mathcal L_-$. The synchronized special triple in~\eqref{guard:threshold} has log odds derivative at least~$\mu\epsilon\tau/2>0$ there, again impossible.
\end{proof}

\subsection{Realizing strong solutions by shooting}

A strong solution need not be periodic. We choose a single initial value for the mean log odds of the competitors and show that some choice keeps their probabilities small and positive for all backward time.

\begin{proposition}\label{shoot}
For every~$a\in\Str_t$ there is a nonempty compact invariant set disjoint from~$K$ on which
\begin{equation*}
 \max_i x_i\le\frac{\kappa a}{m-1}\exp\left(\frac{11}{100m}\right).
\end{equation*}
\end{proposition}
\begin{proof}
Take~$b=t$, $z=w=\zeta=0$, $v=1/2$, $u=1$ and~$\omega_0=1$. Set the neutral circuit exactly, synchronize all copies, and set every equality tester to~$1/2$. Realize a given strong solution by~\eqref{timechange}, which is valid for all time since the solution stays in the inner box. Start each synchronized triple at~$1/2$. For ordinary triples the interval~$[1/2-\eta,1/2]$ is forward invariant in~$\lambda$. At the upper endpoint the derivative is nonpositive since~$U_j\ge0$, and at the lower endpoint it is positive since~$\epsilon M\le\eta^2/4$. The same holds for the special triple as long as~$V\ge\tau$.

Put
\begin{equation*}
 q_0=\frac{\kappa a}{m-1}\,,\qquad X_0=\ell(q_0)\,,\qquad
 \overline X=\frac1m\sum_i X_i\,,\qquad \Delta=\max_i X_i-\min_i X_i\,.
\end{equation*}
Consider the closed region
\begin{equation}\label{guard:strip}
 |\overline X-X_0|\le\frac1{10m}\,,\qquad \Delta\le\frac1{100m}\,.
\end{equation}
There~$|X_i-X_0|\le r:=11/(100m)$. Since~$d\log x_i/dX_i=1-x_i$, we obtain
\begin{equation*}
 q_0 e^{-r}\le x_i\le q_0 e^r\,,\qquad
 V\ge q_0^m e^{-11/100}>\tau\,.
\end{equation*}
Thus until exit all triples stay in the stated interval, and~\eqref{monitors} gives~$|B_i-\kappa a|\le4\eta\kappa a$.

On this range the derivative of probability with respect to log odds is at least~$q_0/2$. Indeed~$q_0\le1/1200$ and~$x_i(1-x_i)\ge q_0(1-r-q_0)$. When~$\Delta=1/(100m)$, subtract the equations for a largest and a smallest coordinate. Taking the maximum over all such pairs gives the upper right derivative bound
\begin{equation*}
 D^+\Delta\le-\frac{q_0}{2}\Delta+8\eta\kappa a
 =\kappa a\left(8\eta-\frac{1}{200m(m-1)}\right)<0\,.
\end{equation*}
On the other hand,
\begin{equation*}
 \overline X'=\frac{m-1}{m}\sum_i x_i-\frac1m\sum_i B_i\,.
\end{equation*}
At~$\overline X-X_0=1/(10m)$ every~$X_i-X_0\ge9/(100m)$, so
\begin{equation*}
 \overline X'\ge\kappa a\left(\frac9{200m}-4\eta\right)>0\,.
\end{equation*}
At the lower face the reverse estimate gives a strictly negative derivative. Thus exits can occur only through the two mean faces and are transverse.

Start all~$X_i$ at a common value in~$[X_0-1/(10m),X_0+1/(10m)]$, keeping all other initial values fixed. If every orbit exits in finite backward time, the first exit face partitions this interval into two disjoint nonempty relatively open sets. The endpoints exit immediately through opposite faces. Openness follows from transversality and continuous dependence up to a time just past the first exit. This contradicts connectedness. A nonexiting orbit satisfies
\begin{equation*}
 0<q_0^m e^{-11/100}\le V\le q_0^m e^{11/100}<\rho\,.
\end{equation*}
Its backward limit set has the required properties.
\end{proof}

\section{Parameter gaps and completeness}\label{closing}

We first identify the entire set reachable from a sink vertex, uniformly in~$t$. Small exterior invariant sets can prevent isolation. The gaps between possible capacities let us separate each of these sets from~$K$ by a trapping neighborhood.

\paragraph{Chain reachability.}
Fix~$0<t<1$. By~\eqref{H}, no parameter of~$\W_t$ lies in any of the intervals
\begin{equation*}
 [\alpha_j,\beta_j]=\left[\frac1{2\pi(j+3/4)},\frac1{2\pi(j+1/4)}\right]\,,\qquad j\ge1\,,
\end{equation*}
since~$1/(2\pi)<1/4$. Let~$q_j(a)$ be~$\rho$ for~$a\le\alpha_j$ and~$\delta(\beta_j)$ for~$a\ge\beta_j$, with linear interpolation between. For a full game profile~$x$ put
\begin{equation*}
 \mathcal B_j=\{x:V\le q_j(a)\}\,,\qquad
 A_j=\{x:\varphi_{-s}x\in\mathcal B_j\text{ for every }s\ge0\}\,.
\end{equation*}
Although~$a$ may vary off the center, the backward orbit of every point of~$A_j\setminus K$ is confined. Lemma~\ref{strict:center} puts it on the center, so~$a$ is constant on the entire two-sided orbit. Proposition~\ref{extract} excludes~$a\ge\beta_j$ by the choice of~$\delta(\beta_j)$, and the gap excludes~$\alpha_j\le a\le\beta_j$. Thus~$a<\alpha_j$. At this parameter the boundary~$V=\rho$ points strictly inward in forward time by~\eqref{rho}. A point with its entire past in the region must be strictly inside, and its future stays there. Points of~$K$ stay in~$K$, and~$\min q_j>0$.

It follows that~$A_j$ is compact, invariant in both directions and contained in~$\Int_X\mathcal B_j$. Lemma~\ref{pre:back} makes~$A_j$ attracting. By Proposition~\ref{extract},
\begin{equation*}
 K\subseteq A_j\subseteq\{V\le C_0\alpha_j\}\,.
\end{equation*}
Thus~$\bigcap_j A_j=K$. Every attracting set containing~$h$ contains~$D(h)$ by Lemmas~\ref{trap} and~\ref{inter}. Consequently~$D(h)=K$ for all~$h\in H$. Moreover~$K$ is Lyapunov stable. Every neighborhood of~$K$ contains some~$A_j$ by compactness, and that~$A_j$ is stable.

\paragraph{Excluding local sources.}
Suppose a local source exists. Its subgame face must allow action~$1$ for every competitor, since the face meets~$\{V>0\}$. At the source the forward gain from entry must be positive for~$x_i=0$ and zero for~$0<x_i<1$. If~$j$ competitors play~$1$ purely, $1\le j<m$, choose among the others an~$i$ with~$\omega_i\le1/(m-j)$. As in~\eqref{cascade}, its gain is at most
\begin{equation*}
 \frac1{4m}+\frac{D}{m-j}-j<0\,,
\end{equation*}
a contradiction. All~$m$ cannot enter since~$V=0$.

Suppose then that no competitor is purely in. Two competitors with~$B_i\le0$ are impossible. Neither could have~$x_i=0$, and if both mix, each makes the other's gain strictly negative. A local source is stationary. By~\eqref{coins} the matching pennies pair must be at a corner or the center. At a corner the appropriate pair~$1\mp2z$ has both~$B_i<0$. At the center duplication forces~$a>0$ and all~$G_i>0$. Hence~$\mu>1/2$ and all triple members and equality testers are interior. Stationarity of the equality testers forces synchronization and~$A_m=a^m$. Since~$V=0$, the special triple then has backward log odds derivative at least~$\mu\epsilon\tau>0$, a contradiction.

\begin{proof}[Proof of Theorem~\ref{main}]
Proposition~\ref{up} gives the upper bounds. For the lower bounds, given~$e$ output~$t=b_e$ as in~\eqref{code}. If~$E_e$ is finite, the finitely many inequalities in the second line of~\eqref{H0} exclude all sufficiently small positive~$a$ from~$\W_t$, since each requires~$a\ge1/(2\pi N+1)$. Choose~$s_0>0$ with~$(0,s_0]\cap\W_t=\varnothing$. Proposition~\ref{extract} now excludes every complete backward orbit in~$0<V\le\delta(s_0)$. Apply Lemma~\ref{pre:back} with~$B=\{V\le\delta(s_0)\}$ and then Lemma~\ref{pre:face}. Thus~$K$ is a minimal attractor.

If~$E_e$ is infinite, the first line of~\eqref{H0} gives strong solutions for a sequence~$a\to0$. Proposition~\ref{shoot} supplies nonempty compact invariant sets disjoint from~$K$ that eventually lie entirely in any prescribed neighborhood of~$K$. Each has positive distance from~$K$. Hence~$K$ is nonisolated and fails even to attract a neighborhood pointwise. Since the sink is unique and~$D(h)=K$, any minimal attractor would have to equal~$K$ by the argument of Proposition~\ref{up}. There is none.

We have proved
\begin{equation*}
 e\in\COF\quad\Longleftrightarrow\quad E_e\text{ is finite}
 \quad\Longleftrightarrow\quad K\text{ is a minimal attractor}\,.
\end{equation*}
All four questions have the same answer on the family. To restrict the input to~$(0,\xi)$ first pad the enumeration program by unused states to obtain an index~$n$ with~$W_n=W_e$ and~$(1+6n)^{-1}<\xi$. Then~$0<b_n<\xi$ by~\eqref{code}. The base game, the sink and a representative are fixed before any index is supplied. Only~\eqref{shift} changes.
\end{proof}

\begin{corollary}\label{noapprox}
Neither attraction of the content nor its failure is semidecidable for rational games. No computable sequence of binary guesses stabilizes to the correct answer on every input. These conclusions persist under the promise of a unique sink with~$D(h)=\cont(H)$.
\end{corollary}
\begin{proof}
The first two procedures would place the problem in~$\Sigma^0_1$ or~$\Pi^0_1$. With stabilizing guesses, either answer could be expressed by the existence of a stage after which all guesses have that value, giving~$\Delta^0_2$. The reduction contradicts strictness of the arithmetical hierarchy~\cite{Soare} in each case.
\end{proof}

\begin{corollary}[Two sinks]\label{two}
Deciding whether two specified distinct sinks lie in a common minimal attractor is~$\sig$-complete. Hardness holds for a fixed number of binary players with exactly two sinks whose representatives are already mutually chain reachable. This construction permits ties.
\end{corollary}
\begin{proof}
Use Proposition~\ref{up} to test minimal attraction of each~$D(h_i)$ and require membership of both specified representatives. These two extra~$\Pi^0_1$ conditions and the finite disjunction preserve the upper bound, also obtained in~\cite[Corollary~6.2]{YuanSunMergers}.

For the lower bound take the independent product with the five-player game in~\cite[Proposition~3.2, $r=2$]{YuanSunMergers}. We recall why this factor works. A neutral fifth player chooses~$1$ with probability~$s$. For each of four active players the gain from entry, according as~$0,1,2,3$ others enter, is respectively
\begin{equation*}
 4s\,,\qquad -1\,,\qquad 1\,,\qquad -4(1-s)\,.
\end{equation*}
The two sinks are the bands with at most one and at least three active entrants. Switching the neutral action allows ties within each band. The middle layer has exits to both and no return. At~$s=1$ the invariant diagonal of the four active probabilities satisfies
\begin{equation*}
 \dot z=z(1-z)^2\big[4(1-z)^2-3z(1-z)+3z^2\big]>0
 \qquad(0<z<1)\,.
\end{equation*}
Complementing actions at~$s=0$ gives the reverse connection. Thus every attracting set contains both bands by Lemmas~\ref{pre:face} and~\ref{pre:back}.

Let~$\Pi_s(0)=0$ and let the successive increments of~$\Pi_s$ be the four gains. Its expectation~$\Phi$ at the random number of entrants has derivative
\begin{equation*}
 \dot\Phi=\sum_{i=1}^4 x_i(1-x_i)(\partial_{x_i}\Phi)^2\,,
\end{equation*}
since each partial derivative is the corresponding expected gain and~$s$ is constant. It increases strictly off the stationary set. As in~\cite[Lemma~3.1]{YuanSunMergers}, a point in the difference of nested attracting sets has backward limit in that difference by Lemma~\ref{pre:back}. The limit set is stationary since~$\Phi$ is constant on it. Thus the two sets differ on the stationary set. The same conclusion holds for any distinct attracting sets by intersecting them, since both contain the bands. Each trace is relatively closed and open among stationary points, as every stationary point in an attracting neighborhood belongs to the attracting set. The semialgebraic stationary set has finitely many connected components~\cite[Theorem~2.23]{Coste}, so only finitely many attracting sets occur. By~\eqref{intersection} the two bands have the same attracting reachable set~$A_*$, which is minimal and isolated.

In the product the sinks are the products of the factor sinks. The reachable set from a pair of pure vertices is the product of their reachable sets~\cite[Lemma~5.1]{YuanSunMergers}. Project chains in one direction. In the other, pad the shorter chain at its fixed starting point and pair the steps. Both product sinks therefore have reachable set~$K\times A_*$. It is isolated when~$K$ is isolated by taking a product of isolating neighborhoods. Otherwise an extra full orbit arbitrarily near~$K$ can be paired with an orbit in~$A_*$. Thus the common reachable set is isolated exactly in the affirmative instances of the reduction, and~\eqref{mutual} gives the result.
\end{proof}

\paragraph{Scope.}
In the negative instances of our reduction, no neighborhood of~$K$ is attracted to~$K$ pointwise. This gives the same hardness lower bound for pointwise attraction, while the general upper bound here uses uniformity. The construction gives a fixed finite player count without determining the smallest possible count. Combining independent players into one joint distribution changes the equations, so the reduction gives no corresponding bimatrix lower bound.


\begin{thebibliography}{ALM26}
\raggedright

\bibitem[YS26a]{YuanSunThreshold}
R.~Yuan and Z.~Sun.
A heteroclinic threshold for the replicator dynamics in four-by-four games.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25424814}{doi:10.5281/zenodo.25424814}.

\bibitem[YS26b]{YuanSunCertificates}
R.~Yuan and Z.~Sun.
Quantitative certificates and linear programming for replicator attractors.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25424914}{doi:10.5281/zenodo.25424914}.

\bibitem[YS26c]{YuanSunMergers}
R.~Yuan and Z.~Sun.
Mergers of sink equilibria and isolation in the replicator flow.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25426886}{doi:10.5281/zenodo.25426886}.

\bibitem[YS26d]{YuanSunSmall}
R.~Yuan and Z.~Sun.
Local sources and minimal attractors in small bimatrix games.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25427045}{doi:10.5281/zenodo.25427045}.

\bibitem[YS26e]{YuanSunLowRank}
R.~Yuan and Z.~Sun.
A four-cell test for replicator attraction in low-rank bimatrix games.
Preprint, Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25502164}{doi:10.5281/zenodo.25502164}.

\bibitem[BS23]{BS}
O.~Biggar and I.~Shames.
\href{https://proceedings.mlr.press/v201/biggar23a.html}{The replicator dynamic, chain components and the response graph}.
In \emph{Proceedings of the 34th International Conference on Algorithmic Learning Theory}, PMLR \textbf{201} (2023), 237--258.

\bibitem[BP26]{BP}
O.~Biggar and C.~H.~Papadimitriou.
\href{https://proceedings.mlr.press/v313/biggar26a.html}{Sink equilibria and the attractors of learning in games}.
In \emph{Proceedings of the 37th International Conference on Algorithmic Learning Theory}, PMLR \textbf{313} (2026), 1--21.

\bibitem[AFP22]{AFP}
G.~P.~Andrade, R.~Frongillo, and G.~Piliouras.
No-regret learning in games is Turing complete.
\href{https://arxiv.org/abs/2202.11871}{arXiv:2202.11871} (2022).

\bibitem[Hir26]{Hirota}
D.~Hirota.
When basin probabilities become noncomputable in replicator dynamics.
\href{https://arxiv.org/abs/2612.02944}{arXiv:2612.02944} (2026).

\bibitem[Cos02]{Coste}
M.~Coste.
\href{https://arxiv.org/abs/2611.31550}{\emph{An Introduction to Semialgebraic Geometry}}.
Lecture notes, Institut de Recherche Math\'ematique de Rennes, 2002.

\bibitem[Soa87]{Soare}
R.~I.~Soare.
\href{https://link.springer.com/book/9783540666813}{\emph{Recursively Enumerable Sets and Degrees}}.
Springer, Berlin, 1987.

\bibitem[Hoo66]{Hooper}
P.~K.~Hooper.
\href{https://doi.org/10.2307/2269811}{The undecidability of the Turing machine immortality problem}.
\emph{Journal of Symbolic Logic} \textbf{31} (1966), 219--234.

\bibitem[KO08]{Kari}
J.~Kari and N.~Ollinger.
\href{https://doi.org/10.1007/978-3-540-85238-4_34}{Periodicity and immortality in reversible computing}.
In \emph{Mathematical Foundations of Computer Science 2008}, LNCS \textbf{5162}, Springer, 2008, 419--430.

\bibitem[Gan26]{Ganz}
D.~Ganz.
Polynomial equations at the top of the analytical hierarchy: entire functions, Witt vectors and sequence rings.
\href{https://hexagonmath.org/pdf/2612.00734v1}{Hexagon 2612.00734v1} (2026).

\end{thebibliography}
\end{document}